\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\ee}{\mathrm e}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\PaperTitle{Sharp one-sided detection windows for octave pole-count envelopes}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{5 December 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For absolutely summable exponential expansions with a controlled remainder, suppose the number of upper exponents, counted separately at a shared ordinate, in octave \(j\) is at most a series-dependent multiple of \(2^j a_j\), where \((a_j)\) is any bounded nonnegative sequence. The sharp forward-window scale for the class, up to a series-dependent multiplier, is
\(\bigl(1+\sum_{j\le\lfloor\log_2 U\rfloor}a_j^2\bigr)^{1/2}\).
Detection here means exponentially large weighted positive mass. A prescribed width detects the entire class exactly when its ratio to this scale tends to infinity. In particular, every expansion admits a fixed detection length exactly in the square-summable regime. The upper bound comes from a positive filter whose span is uniform over finite prefixes with bounded square sum. The lower bound uses one expansion, with the prescribed count and an unattained supremum of real parts, on a subsequence of any prescribed diverging sequence of starts.
\end{abstract}
\PaperAssuranceStatus{All proved results in this paper are formalized and verified in Lean. A separate build checked the complete formal statements using pinned dependency binaries. AI reviewers compared the formal and printed statements and examined the written proofs in separate sessions. The same AI model families also contributed to the work. Theorem 1 remains a provisional candidate theorem. No qualified human mathematical reading is documented.}

\section{The octave-envelope classification}
Fix \(0<B<2\) and \(\theta<B\). An admissible expansion has the form
\[
 g(u)=\sum_{\rho}c_\rho\ee^{\rho u}+O(\ee^{\theta u}),\qquad
 \sum_\rho |c_\rho|<\infty .
\]
Here \(g\) is real and locally integrable on \([0,\infty)\). The distinct exponents have nonzero coefficients, and the exponents and coefficients respect conjugation. The coefficients at real exponents are positive. Each bounded height range contains finitely many exponents. The real parts belong to \([0,B]\) and have supremum \(B\). These restrictions on the real parts retain the predecessor's comparison class. Above \(\theta\) the exponents are actual simple poles of the Laplace transform. The coefficient sum gives normal convergence of the partial fractions off the locally finite spectrum, and the local integrability and eventual remainder bound yield a holomorphic remainder transform there.

For \(j\ge0\), write \(n_j(g)=\#\{\rho:2^j\le\Ima\rho<2^{j+1}\}\), counting distinct exponents with a shared ordinate separately. The count refers to the chosen expansion. In particular, membership of a function means it admits an expansion with that count. Fix any bounded nonnegative sequence \(a=(a_j)_{j\ge0}\). Let \(\mathcal C(a)\) be the class with \(n_j(g)\le C_g 2^j a_j\) for all sufficiently large \(j\). Finite initial exceptions are allowed. Put
\[
 S(J)=\sum_{0\le j\le J}a_j^2,\qquad
 q(U)=\sqrt{1+S(\lfloor\log_2 U\rfloor)}\quad(U\ge1).
\]
\[
 I_\theta(U,W)=\int_U^{U+W}\ee^{-\theta u}\max(g(u),0)\,du.
\]
A width \(H\) detects a class if for each member some \(d>0\) gives
\(I_\theta(U,H(U))\ge\ee^{dU}\) for every sufficiently large real \(U\).

\begin{theorem}[Sharp octave-envelope classification]\label{thm}
For every \(g\in\mathcal C(a)\), some \(C,d>0\) give \(I_\theta(U,Cq(U))\ge\ee^{dU}\) eventually.
An arbitrary positive finite width \(H\) detects \(\mathcal C(a)\) if and only if \(H(U)/q(U)\to\infty\).
Every expansion in the class admits a fixed detection length if and only if \(\sum_j a_j^2<\infty\).
If \(\sum_j a_j^2=\infty\), then for every \(D_0>0\) and every sequence of starts tending to infinity, one expansion in the class has zero remainder, unattained supremum \(B\), and is strictly negative on the closed windows of width \(D_0q(U)\) along a subsequence of those starts.
\end{theorem}

The upper bound begins with the regular zero grid of the transform of a uniform law. We move the zeros onto the target exponents and add smoothing factors. Exponential tilting then lets us prove positivity throughout the support. The main step is to retain all the damping factors in the far part of tilted Fourier inversion. The resulting error depends on the variance scale of the baseline density even when the tilt is unbounded. The predecessor's pointwise far bound also uses all smoothing factors. Keeping their full contribution in the integral comparison removes its terminal-height allowance \cite[\S\S4--5]{critical}. The filter cancels unwanted modes and preserves an aligned mode. Its density bound turns a positive average into a lower bound for the weighted positive mass. In the lower bound a Poisson integral pays for the square sum of the occupied octaves. Removing only \(\lfloor\sqrt{S(J)}\rfloor\) terminal octaves makes the number of new frequencies \(o(U)\) while retaining almost all the sum. This lets the new block dominate on each prescribed window.

Paper ten \cite{triple} proves the endpoint \(a_j\asymp(j\log j)^{-1/2}\) and fixed lengths for \(a_j\asymp j^{-1/2}(\log j)^{-b}\) with \(b>1/2\), using a global count. For these regular envelopes summing the geometric octave counts gives the corresponding global bound. Kozma and Oravecz \cite[Thm.~1]{ko} and Kadlec \cite[\S4]{kadlec} bound zero gaps or one-sign intervals for finite trigonometric sums by a sum of reciprocal frequencies. The first sparse example below has a divergent reciprocal sum. Mitkovski and Poltoratski \cite[\S6, Thm.~6.1]{mp} show that a Fourier spectral gap forces a signed measure to change sign between consecutive points of a uniform sequence, in their stated sense. Here a pole-count envelope controls the size of a weighted positive part at every sufficiently late origin.

\paragraph{Two sparse examples.}
Set \(j_1=16\) and \(j_{k+1}=2^{2^{j_k}}\). Set the envelope to zero off these octaves.
For \(a_{j_k}=1/k\), the square sum converges and every member admits a fixed length.
A spectrum with \(\lfloor 2^{j_k}/k\rfloor\) upper ordinates in the \(k\)-th occupied octave has divergent reciprocal-ordinate sum, since each octave contributes \(\asymp1/k\).
For \(a_{j_k}=1/\sqrt{k}\), put \(K(U)=\#\{k:j_k\le\lfloor\log_2 U\rfloor\}\).
The sharp scale is \(\asymp\sqrt{1+\log(1+K(U))}\) by the harmonic-sum estimate. For each \(D>0\) and each prescribed sequence \(U_n\to\infty\), there is an expansion strictly negative on the closed windows of width \(Dq(U_n)\) along a subsequence. The expansion may depend on \(D\) and on the sequence. The count permits arbitrary locations within the occupied octaves. The obstruction constructs particular locations.

\section{Positive filters with a uniform support bound}
For a finite measure \(\mu\) on \(\R\), use the bilateral transform
\(\widehat\mu(s)=\int\ee^{sv}\,d\mu(v)\) when the support is compact.
\begin{lemma}\label{filter}
Fix \(K>0\). There is a fixed dyadic \(X_0\) such that any finite conjugate-symmetric list of targets with \(|\Rea s|\le K\), \(|\Ima s|\ge X_0\) is annihilated, with multiplicities, by the transform of a probability supported on a forward interval of length
\[
 O_K\!\left(1+\Big(\sum_{X=2^j}(n_X/X)^2\Big)^{1/2}\right).
\]
Here \(n_X\) counts upper target occurrences in \([X,2X)\). No separation of targets is required.
\end{lemma}

\begin{proof}
Write \(D^2=\sum_X(n_X/X)^2\). Use \(L=16A(1+D)\) for a fixed absolute \(A\ge6\), and \(h_0=\pi/L\).
Split occupied octaves by parity and construct a probability for each color. Their convolution has the desired zeros. The empty list can use a point mass.
For one color the starting transform \(U_L(s)\), where \(U_v(s)=\sinh(vs)/(vs)\), is that of the uniform law on \([-v,v]\) with \(v=L\). Its nonzero zeros are the simple grid points \(ikh_0\).

\paragraph{Block construction (redistribution and rounding).}\label{construction}
In the octave \([X,2X)\) with \(n=n_X\) upper targets set
\[
 a_X=\max(1+K,An/L),\qquad r_X=X/8,\qquad
 E_X=1+\log(2+XL)+n a_X/X .
\]
Choose \(X_0\ge16(1+K+\pi)\). Then \(a_X/X\le 1/16\) by this choice and \(n/X\le D\). For each target, translate the Cauchy probability of scale \(a_X\) to its ordinate, truncate at distance \(r_X\) and redistribute the removed mass uniformly over the two wings \(r_X/2\le |v|\le r_X\) in centered coordinates. In centered coordinates the resulting probability density \(p_X\) is even and has variance \(O(a_X X)\). Since the removed mass is at most \(2a_X/(\pi r_X)\),
\[
 n\|p_X\|_\infty\le (1+2(a_X/r_X)^2)/(Ah_0)\le1/(2h_0).
\]
Subtract the translated densities from the background \(1/h_0\) over the smallest interval with endpoints in \(h_0(\mathbb Z+1/2)\) containing \([7X/8,17X/8]\). Residual mass is an integer because the background mass is the old grid count and the subtractions have unit mass. If the residual mass is \(m\), replace the old grid points by the targets and the residual quantiles of cumulative masses \(k+1/2\), \(0\le k<m\), measured from the left endpoint. Reflect these replacements below the real axis by complex conjugation. Each parity has disjoint replacement intervals, contained in \([0.8X,2.2X]\) on the upper side for \(X_0\) large enough. Write \(R_X\) for the resulting monic rational quotient. Its numerator and denominator degrees agree and \(R_X(b)>0\) for real \(b\). The product \(U_L\prod_X R_X\) is entire because each denominator is paid for by one distinct old grid zero. Coincident targets still give their full multiplicities, even when they lie on the old grid.

Apply Lemma~\ref{blocks} below to the resulting quotient. Its estimates \eqref{global}--\eqref{local} use absolute constants even when \(X_0\) is fixed and the list varies.

\paragraph{Support.}
Include \(X_0\) as a dummy scale if needed, with \(R_{X_0}=1\) and \(E_{X_0}=1+\log(2+X_0 L)\) in that case. For fixed large \(M\), put \(m_X=\lceil ME_X\rceil\) and set
\[
 F_0=U_L\prod_X U_{1/X}^{m_X},\qquad R=\prod_X R_X,\qquad F=F_0R.
\]
The inverse of \(F\) is initially a signed continuous real density, supported in \([-P,P]\) for \(P=L+\sum_Xm_X/X\). Indeed, the pole cancellation gives an entire function, the rational quotient is bounded outside a disk for each fixed list, and the uniform factors give \(O((1+|s|)^{-3}\ee^{P|\Rea s|})\) there. For any fixed real \(b\), the decay makes the horizontal sides vanish when the inverse integral is shifted to \(b+i\R\). If \(f\) is the inverse on \(i\R\), then
\[
 f(v)=\frac{\ee^{-bv}}{2\pi}\int_\R F(b+it)\ee^{-itv}\,dt,
 \qquad |f(v)|\ll_{\rm list} \ee^{-bv+P|b|}
 \quad (|b|\ \text{large}).
\]
Sending \(b\to+\infty\) for \(v>P\) and \(b\to-\infty\) for \(v<-P\) gives the support. The shifted inverse without the prefactor is \(\ee^{bv}f(v)\). Conjugation gives realness. The support budget is uniform since
\[
 \sum_X\frac{1+\log(2+XL)}X
 \ll \frac{1+\log(2+X_0L)}{X_0},\qquad
 \sum_X\frac{na_X}{X^2}
 \le (1+K)D\Big(\sum_{X\ge X_0}X^{-2}\Big)^{1/2}+\frac A L D^2 .
\]
Both sums are over dyadic scales. Including ceilings yields \(P=O_K(L)\).

\paragraph{The far estimate is uniform in the last octave.}
At real tilt \(b\) put
\[
 \ell=(L^{-1}+|b|)^{-1},\quad \lambda_X=X+|b|,\quad \lambda_0=X_0+|b|,\quad
 V=\sum_Xm_X/\lambda_X^2,\quad r_b=(\log R)'(b).
\]
Let \(\Phi(t)=F_0(b+it)/F_0(b)\) and \(\Psi(t)=F(b+it)/F(b)\). Both real denominators are positive.
A tilted uniform of radius \(v\) and scale \(\lambda=v^{-1}+|b|\) has variance \(O(\lambda^{-2})\). Its normalized transform is bounded both by \(\min(1,C\lambda/|t|)\) and by \(\exp[-c\min(1,t^2/\lambda^2)]\), uniformly in the tilt \cite[\S5.1]{critical}. The distance from the favored endpoint, multiplied by \(\lambda\), has density proportional to \(\exp[-\kappa y/(1+\kappa)]\) on \([0,2(1+\kappa)]\), where \(\kappa=v|b|\). The endpoint laws at \(\kappa=0\) and \(\kappa=\infty\) are uniform and exponential, respectively. The densities have uniformly bounded third moments and continuous variances with positive minimum, using exponential domination for \(\kappa\ge1\). Taylor expansion of the squared modulus, using the difference of two independent samples, gives the quadratic bound near zero. On a compact annulus in \(t/\lambda\), continuity in \(\kappa\) and strict contraction for each of these densities give uniform contraction. For instance, if \(\kappa>0\) and \(x=vt\), then
\[
 \left|\frac{U_v(b+it)}{U_v(b)}\right|^2
 =\frac{\kappa^2}{\kappa^2+x^2}
   \left(1+\frac{\sin^2 x}{\sinh^2\kappa}\right).
\]
Since \(\sinh\kappa\ge\kappa\) and \(\kappa\coth\kappa\le1+\kappa\), its modulus is at most \((1+\kappa)/|x|=\lambda/|t|\) for \(t\ne0\). For \(b=0\) the same bound follows from the sinc formula.

For \(|t|\le\eta\lambda_0\), \eqref{local} bounds the log error after the linear term \(itr_b\) by \(CVt^2/M\). The uniform factors give Gaussian damping and the baseline factor \(O((1+\ell|t|)^{-1})\). With \(M\) large, integration gives
\[
 \int_{|t|\le\eta\lambda_0}|\Psi(t)-\ee^{itr_b}\Phi(t)|\,dt
 \ll \frac1M\int_\R\frac{Vt^2\ee^{-cVt^2}}{1+\ell|t|}\,dt
 \ll \frac{1}{M(\ell+\sqrt V)}.
\]
Use first the denominator \(1\), then \(\ell|t|\), and take the smaller bound.

On the far range, use \eqref{local} for a block if \(|t|\le\eta\lambda_X\), using that the linear term is imaginary, and otherwise use \eqref{global} and the bound at the center. The bounded normalized log cost is \(O_\eta(E_X\min(1,t^2/\lambda_X^2))\). If a removed grid point \(ikh_0\) of block \(X\) is within \(h_0/3\) of \(b+it\), then \(|b|\le h_0/3\) and \(|t|\ge0.8X-h_0/3>\eta\lambda_X\). Thus this is a far block. The point is unique within the color and every other near-pole loss is bounded by \(\log3\), which is charged only in far blocks. The baseline uniform pays the unique unbounded loss:
\[
 |U_L(b+it)|/U_L(b)\ll |b+it-ikh_0|/h_0
 \quad\text{for }|b+it-ikh_0|\le h_0/3.
\]
This follows from the simple zero and the hyperbolic sine formula with \(k\ne0\). At exact coincidence take the removable limit. If a target is on the grid, the removed denominator consumes the old simple zero and the numerator keeps the target multiplicity. With no point within the stated distance the baseline ratio is bounded by one. Reserve four \(X_0\)-uniforms for the integrable tail, where only quadratic decay is needed. All other factors absorb the bounded costs for \(M\) large, including the \(X_0\) cost, since \(m_{X_0}-4\ge m_{X_0}/2\). For both normalized transforms this gives the bound
\[
 C(1+|t|/\lambda_0)^{-2}
 \exp\!\left[-c\sum_Xm_X\min(1,t^2/\lambda_X^2)\right].
\]
The exponent uses all the blocks. For \(|t|\ge\eta\lambda_0\) and \(\eta\le1\), each minimum is at least \(\eta^2\lambda_0^2/\lambda_X^2\). Set \(W_b=\lambda_0^2 V\ge m_{X_0}\). The integrated far error is at most \(C\lambda_0\ee^{-c_\eta W_b}\). Since \(\lambda_0\ell=(X_0+|b|)/(L^{-1}+|b|)\le 1+X_0L\) and \(\lambda_0\sqrt V=\sqrt{W_b}\), relative to \((\ell+\sqrt V)^{-1}\) it is at most
\[
 C(1+X_0L+\sqrt{W_b})\ee^{-c_\eta W_b}.
\]
Since \(W_b\ge M(1+\log(2+X_0L))\), this tends to zero uniformly as \(M\to\infty\). In particular neither unbounded tilt nor a growing number of high blocks enters the onset.

\paragraph{Positivity up to the support edges.}
The tilted baseline density is log-concave by Pr\'ekopa's convolution theorem \cite[Thm.~7]{prekopa} and has variance \(O(\ell^2+V)\). Its value at its mean is at least \(c/(\ell+\sqrt V)\) by Jensen's inequality and the Gaussian entropy bound \cite[\S5.2]{critical}. The constants can be fixed before the list. First take absolute \(A\ge6\) and a small absolute disk fraction \(\eta\). The block estimates have absolute constants when \(X_0\ge16(1+K+\pi)\). The tilted-uniform and mean-density constants are absolute as well. Next take \(M\) absolute, large enough for absorption in both ranges, \(m_{X_0}\ge8\), and the sum of inverse-transform errors smaller than the mean-density lower bound. Finally choose \(X_0\) for \(K\) and receive the list, which determines \(L\). The inverse of \(\ee^{itr_b}\Phi(t)\) is the baseline tilted density translated by \(r_b\). At \((\log F_0)'(b)+r_b\) it takes its value at the baseline mean. The error bound therefore makes the tilted inverse of \(F/F(b)\) positive at that point. For each finite list the first term tends to the corresponding support edge as \(b\to\pm\infty\), and the second tends to zero since it is a finite sum of reciprocal linear factors. The translated mean varies continuously, so the intermediate value theorem supplies positivity throughout the interior. The untilted density has the same sign there, and continuity supplies edge nonnegativity. Normalize at zero, translate forward, and convolve colors. This proves the lemma.
\end{proof}
\subsection{Block estimates under the actual rounding hypotheses}
\begin{lemma}\label{blocks}
Let \(L\ge1\), \(h_0=\pi/L\), \(K>0\), and \(X\ge16(1+K+\pi)\). Take \(n\ge1\) upper targets \(b_i+i\gamma_i\), with \(|b_i|\le K\) and \(X\le\gamma_i<2X\). Use a scale \(a_X\ge 1+K\) with \(a_X\le X/16\) and \(n/(\pi a_X)\le1/(6h_0)\). Form the quotient \(R_X\) by Cauchy redistribution, half-grid rounding and conjugate reflection as in the block construction (p.~\pageref{construction}). Put \(E_X=1+\log(2+XL)+n a_X/X\). For real \(b\), let \(\lambda_X=X+|b|\) and let \(D_X(s)\) denote distance to the removed grid points. With absolute \(C,\eta>0\),
\begin{align}
 |R_X(s)|&\le \ee^{C E_X}\max\{1,h_0/D_X(s)\}\quad(D_X(s)>0), \label{global}\\
 |d_X(b)|&\le C E_X,\qquad
 |d_X''(s)|\le C E_X/\lambda_X^2
 \quad (|s-b|\le\eta\lambda_X), \label{local}
\end{align}
where \(d_X=\log R_X\) on the disk, chosen real at \(b\). The first bound includes numerator zeros away from the old grid. At a removed grid point the filter is evaluated by taking the limit of the product after cancellation.
\end{lemma}

\begin{proof}
The proof follows the predecessor's decomposition \cite[\S4]{critical}. We give the estimates with the stated parameters. For one upper band, let \(\mathcal T\) be the target atoms, \(\mathcal P\) their redistributed densities, \(\mathcal Q\) the remaining density, \(\mathcal A\) its quantile atoms, \(\mathcal G\) the grid atoms and \(\mathcal H\) the background. We have \(\mathcal P+\mathcal Q=\mathcal H\). The logarithmic potential of \(\mathcal T+\mathcal A-\mathcal G\) is the sum of the contributions of
\[
 \mathcal T-\mathcal P,\qquad \mathcal A-\mathcal Q,\qquad \mathcal H-\mathcal G.
\]
Use the same decomposition for the reflected band. The density bound in Lemma~\ref{filter} follows here from \(a_X/r_X\le1/2\) and \(n/(\pi a_X)\le1/(6h_0)\). Thus the residual density is positive and the quantiles exist. The quantile and grid discrepancies vanish at each endpoint and are bounded by one between endpoints.

\paragraph{Continuous comparison.}
Convolution of the Cauchy probability of scale \(a_X\) with the log-distance kernel gives
\[
 \int_{\R}\log|s-i(\gamma_i+v)|\,\frac{a_X\,dv}{\pi(a_X^2+v^2)}
 =\log\bigl|\,|\Rea s|+a_X+i(\Ima s-\gamma_i)\bigr|.
\]
For \(\Rea s>0\), differentiation in \(\Rea s\) is the convolution of Poisson kernels, whose scale parameters add. The integration constant is fixed by subtracting \(\log(\Rea s)\) and taking \(\Rea s\to\infty\). Reflection and local log integrability give the other real parts. This potential dominates that of the target because \(|\Rea s-b_i|\le|\Rea s|+a_X\).

In scaled coordinates \(v/r_X\), \(r_X=X/8\), the discarded tail density is at most \(C(a_X/r_X)|v/r_X|^{-2}\) outside \([-1,1]\), as a density in the scaled variable. The redistributed wing density is at most \(C a_X/r_X\) on \([-1,1]\) in that variable, and the two masses agree. Hence the \(\log r_X\) terms cancel. For the scaled observation point \(z\), subtract \(\log(1+|z|)\) from the kernel on both distributions. The tail contribution is bounded above by its \(\log(1+|v/r_X|)\) moment. The wing contribution is bounded below using local log integrability for \(|z|\le2\), and \(|z-v/r_X|\ge(1+|z|)/3\) otherwise. The resulting loss in the upper comparison is \(O(a_X/r_X)\) per target. Thus \(\mathcal T-\mathcal P\) costs at most \(Cna_X/X\).

\paragraph{Clipped rounding.}
Clip log distance below at \(\log h_0\). On either rounding interval it first decreases and then increases, and its variation is at most \(2\log(1+|I|/h_0)\) on an interval \(I\) of length \(|I|=O(X)\). For example the ratio of maximal to minimal clipped distance is at most \(1+|I|/h_0\) by the triangle inequality. Integration by parts against the cumulative discrepancies bounds each error by that variation. Clipping costs \(O(1)\) for either continuous density, since it is bounded by \(1/h_0\) and the negative log singularity has integral \(O(h_0)\) in the part where clipping applies. Clipping the numerator atoms only raises their potential. On restoring the grid denominator, at most one grid point can lie within \(h_0/3\) of the observation point, and at most a bounded number can lie within \(h_0\). Every loss apart from the closest one is bounded by an absolute constant. These facts yield \eqref{global}.

\paragraph{Local derivative comparison.}
The targets, grid, and all segments used in the smoothing or target displacement have absolute imaginary part at least \(7X/8-h_0\) and real part of modulus at most \(K\). Their distance from \(b\) is at least \(\max(|b|-K,7X/8-h_0)\gg\lambda_X\). Choosing \(\eta\) small preserves this distance throughout the disk. The quotient is positive on the real axis by conjugation, so a branch real at \(b\) exists. For derivative order \(k=0,2\), displacing \(i\gamma_i\) to the target costs \(O(K/\lambda_X^{k+1})\). Spreading \(i\gamma_i\) costs \(O(a_X X/\lambda_X^{k+2})\) by the second moment and evenness of the redistributed law. At order zero use real log values at the center. At order two use the analytic log derivative. In the two rounding terms apply integration by parts to the differentiated kernels. Their variation on either interval is \(O(X/\lambda_X^{k+1})\). Summing and using \(a_X\ge K\), \(X\le\lambda_X\) gives order-zero error \(O(1+na_X/X)\) and second derivative \(O((1+na_X/X)/\lambda_X^2)\), which imply \eqref{local}.
\end{proof}

\section{From a positive filter to detection}
Choose \(\theta<\sigma<B\). If there is a real exponent above \(\sigma\), select the largest such exponent. Otherwise select an upper nonreal exponent above \(\sigma\) with least ordinate, breaking ties by largest real part. Local finiteness gives the second selection. Write the selected exponent as \(\beta_*+i\omega\), with \(\omega\ge0\). Normalize by \(\ee^{-\beta_*u}\). The unwanted upper pairs are the nonreal exponents above \(\sigma\) other than the selected pair. In the real branch all real terms above \(\sigma\) are retained with positive coefficients.

Use \(K=B\) in Lemma~\ref{filter}. Fix a height floor above \(X_0+2|\omega|+1\) and large enough that the eventual envelope applies through its adjacent octaves. For unwanted pairs above this floor with \(\gamma=\Ima\rho\le U\), apply Lemma~\ref{filter} to the targets
\[
   (\Rea\rho-\beta_*)+i(\gamma+k\omega),\qquad k=0,\pm1,
\]
and their conjugates. When \(\omega=0\) the repetitions simply count with multiplicity. The real parts stay in a fixed strip. At large heights a fixed shift crosses at most one octave boundary. The normalized target count \(n'_j/2^j\) is at most \(3C_g(a_{j-1}/2+a_j+2a_{j+1})\), with counts from below the floor omitted. If \(J=\lfloor\log_2 U\rfloor\), the bound at \(j=J\) omits \(a_{J+1}\) because the source ordinates are at most \(U\). Only octave \(J+1\) can be added above \(J\), fed by octave \(J\) alone once \(U\) is large. Squaring and summing gives \(O_g(1+S(J))\). The probability has forward span \(O_g(q(U))\).

\paragraph{Protect the selected multiplier.}
Choose the phase after constructing the filter for the full shifted list. In the nonreal branch reweight the probability by \(1+\cos(\omega v-\phi)\). The three canceled moments preserve each unwanted zero. With \(P(t)=\widehat\mu(it)\) for the original Fourier values, the unnormalized selected multiplier becomes
\[
 P(\omega)+\ee^{-i\phi}P(2\omega)/2+\ee^{i\phi}/2.
\]
Its squared modulus averages at least \(1/4\) over the four quarter turns. Some phase gives modulus at least \(1/2\). The nonnegative weight has mass between that modulus and two. Normalize to obtain modulus at least \(1/4\). In the real branch no reweighting is needed and the selected multiplier is one.

For each of the finitely many unwanted low pairs, convolve a two-point probability at \(0,\pi/\gamma\), with weights proportional to \(1,\ee^{-(\Rea\rho-\beta_*)\pi/\gamma}\). This kills that pair. In the nonreal branch \(\gamma\ge\omega\), so a factor could kill the selected multiplier only when \(\gamma=\omega\) and \(\Rea\rho=\beta_*\). The identical selected exponent is excluded. The fixed finite product retains positive selected modulus and adds bounded span.

\paragraph{Tail, density and the weighted integral.}
Append \(\lceil(B-\beta_*+1)U/\log 2\rceil\) uniform probabilities on \([0,8/U]\). For an unwanted ordinate \(\gamma>U\), its normalized real part is at most \(B-\beta_*\), so one uniform multiplier is bounded by \((1+\ee^{8(B-\beta_*)/U})/8<1/2\) eventually. At the selected ordinate each factor has modulus \(1-O_\omega(U^{-2})\). Thus the appended product retains a positive selected modulus, has bounded span, and gives density at most \(U/8\).

At a real origin \(t\in[U,U+O_g(1)]\) align the surviving nonreal pair by advancing at most one period. In the real branch take \(t=U\). On the averaging interval the normalized terms at real parts at most \(\sigma\) and the remainder are \(O_g(\ee^{-(\beta_*-\sigma)U}+\ee^{-(\beta_*-\theta)U})\). The discarded high tail contributes \(O_g(\exp[-U+O_g(q(U)+1)])\) to the average by the multiplier bound and absolute summability. In the real branch all other retained real terms above \(\sigma\) contribute nonnegatively. Termwise integration on compact intervals follows from absolute uniform convergence. Since \(q(U)=O(\sqrt{1+\log U})\), the average of normalized \(g\) is eventually bounded below by a positive constant \(c_g\). Replacing \(g\) by its positive part only increases it. With support in \([U,U+Cq(U)]\), the density bound gives
\[
 c_g\le (U/8)\ee^{-(\beta_*-\theta)U} I_\theta(U,Cq(U)).
\]
This proves the upper bound for each \(0<d<\beta_*-\theta\) eventually. If \(H/q\to\infty\), use monotonicity in length.

\paragraph{Remark on the square-summable case.} When \(S(J)\) is bounded the preceding estimate already gives a fixed length. A compact limit also works directly. The finite probabilities have common compact forward support. A weak limit is a probability and cancels all shifted moments, since each moment is continuous on that compact interval and is zero for all sufficiently long prefixes. Only vanishing of the moments is needed here. The limit cancels the whole high list, so the appended tail factors are unnecessary. The phase choice applies to the limit once. The finite low factors and a sufficiently short fixed uniform convolution give a bounded density and preserve the selected multiplier.

\section{One expansion with prescribed negative windows}
Suppose \(S(J)\to\infty\). Fix \(D_0>0\) and a sequence of real starts tending to infinity. For a proposed start \(U\), put
\[
 J=\lfloor\log_2 U\rfloor,\qquad k=\lfloor\sqrt{S(J)}\rfloor,\qquad h=D_0q(U).
\]
At each stage the first available octave \(s_0\ge1\) is fixed before \(U\) is selected. Use only \(s_0\le j\le J-k\). Since \(a\) is bounded, \(k<J\) eventually, and
\[
 \sum_{s_0\le j\le J-k}a_j^2
 \ge S(J)-S(s_0-1)-k\|a\|_\infty^2
 =(1-o(1))S(J).
\]
A cutoff at a fixed fraction of \(J\) could remove most of the sum for an irregular envelope. Trimming by its square root avoids that loss.

\paragraph{Finite separation on the closed interval.}
Fix \(A_1=64D_0\) and put \(m_j=\lfloor A_1 2^j a_j\rfloor\). Omit zero counts. Put \(m=m_j\) equally spaced nodes in \([X,X+m/(64h)]\) for \(X=2^j\), including both endpoints when \(m\ge2\) and using \(X\) alone when \(m=1\). Eventually all bands lie inside their assigned octaves, since \(a\) is bounded and \(h\to\infty\). With \(Z\) the total node count, \(Z=O(A_1\|a\|_\infty U2^{-k})=o(U)\). The floor changes the normalized occupancy vector by an \(\ell^2\) error at most \((\sum_{j\ge0}2^{-2j})^{1/2}\). Thus
\(\sum_j(m_j/2^j)^2=(1+o(1))A_1^2 S(J)\).

For any probability \(\nu\) on \([0,h]\), put \(F(z)=\int\ee^{izt}\,d\nu(t)\). In the upper half-plane \(|F|\le1\) and \(F(i)\ge\ee^{-h}\). The disk submean inequality at \(i\) via a disk parametrization of the half-plane, then Fatou's lemma for the nonnegative loss, give
\[
 \int_\R-\log|F(x)|\,\frac{dx}{\pi(1+x^2)}\le h
\]
as in \cite[\S2]{critical}. This also accounts for boundary zeros.

Suppose all node values have modulus at most \(\ee^{-10Z}\). On a band of \(m\) nodes the sum of absolute Lagrange basis functions is at most \((2e)^{m-1}\). For equally spaced nodes the bound for the \(i\)-th basis is \((m-1)^{m-1}/(i!(m-1-i)!)\), with a single node having basis one. Real and imaginary interpolation remainders give at most \(2(hw)^m/m!\) for width \(w=m/(64h)\) because \(|F^{(m)}(x)|\le h^m\). Therefore
\[
 |F(x)|\le (2e)^{m-1}\ee^{-10Z}+2(m/64)^m/m!\le\ee^{-m}
\]
on the full closed band. The last inequality uses \(m\le Z\) and \(m!\ge(m/e)^m\), including \(m=1\). The half-plane density denominator on each band is at most \(16X^2\) for large \(U\), because the band width is \(o(X)\) uniformly and \(X\ge2\). The disjoint bands contribute in total at least \(\sum_j(m_j/2^j)^2/(1024h)\) to the loss. Its ratio to \(h\) tends to \(A_1^2/(1024D_0^2)=4\) for the fixed first octave \(s_0\). Thus the loss exceeds \(2h\) eventually. Hence every probability has some node value of modulus greater than \(\ee^{-10Z}\).

The compact convex hull of \(v(t)=(\cos\gamma t,\sin\gamma t)_\gamma\), \(0\le t\le h\), has distance at least \(\ee^{-10Z}\) from the origin. The direction of its closest point gives a projection at least that distance on every \(v(t)\). Divide the resulting trigonometric polynomial by \(\sqrt{2Z}\). Cauchy--Schwarz bounds the total exponential coefficient mass by one, and \(P(t)\ge\ee^{-12Z}\) on the closed interval.

\paragraph{Assemble the series without changing the count.}
Choose \(\max(0,\theta)<\beta_0<\beta_1<\cdots\uparrow B\). At stage \(n\) fix the first octave above the preceding used range and set
\[
 d_n=2^{-n}\ee^{-B(E_{n-1}+1)},\qquad E_0=0,
\]
before choosing \(U_n\). Take \(U_n\) from the prescribed sequence with strictly increasing indices. Require \(k<J\), \(J-k\ge s_0\), \(h>A_1\|a\|_\infty/64\), at least one node, and Poisson loss budget \(\sum_j(m_j/2^j)^2/(1024h)>2h\). Also require \(U_n>E_{n-1}\) and
\[
 d_n\exp[(\beta_n-\beta_{n-1})U_n-12Z_n]\ge3 .
\]
For the fixed stage and first octave the trim, rounding and energy limits give the first requirements. Since \(Z_n=o(U_n)\), the amplitude inequality is eventual as well. Set \(E_n=U_n+h_n\) and
\[
 g(u)=-\sum_{n\ge1}d_n\ee^{\beta_n u}P_n(u-U_n).
\]
The coefficient mass is at most \(\sum_n d_n\le1\), and the expansion converges uniformly on compact \(u\)-intervals with zero remainder. On \([U_n,E_n]\) the current term is at most \(-3\ee^{\beta_{n-1}u}\). Earlier terms have total modulus at most \(\ee^{\beta_{n-1}u}\). For \(k>n\), \(u\le E_{k-1}\) gives \(d_k\ee^{\beta_k u}\le2^{-k}\). Thus
\[
 g(u)\le -2\ee^{\beta_{n-1}u}+\sum_{k>n}2^{-k}<0
 \qquad(U_n\le u\le E_n).
\]
Every block retains a nonzero coefficient and has no zero frequency. The used octave ranges are disjoint and each surviving ordinate lies in its assigned octave. Hence \(n_j(g)\le A_1 2^j a_j\) on the very series giving these negative windows. At any real height the cumulative count takes the completed earlier octaves and the actual prefix of the terminal one. The spectrum has unattained supremum \(B\) and is locally finite. Its partial fractions converge normally off the spectrum, with simple noncancelled poles. This proves the stated obstruction.

\paragraph{Necessity for arbitrary widths.}
If \(H/q\) fails to diverge when \(S\) diverges, take a sequence with \(H(U)\le D_0q(U)\) and apply the obstruction. If \(S\) is bounded, failure supplies bounded widths along a diverging sequence. Choose a sufficiently small \(\omega>0\) so the arcs of length \(\omega H(U)\) are shorter than a negative half-period. Along a subsequence \(\omega U\) converges modulo \(2\pi\), and one phase places all the late arcs strictly in the negative half-period. Then \(\ee^{Bu}\cos(\omega u+\phi)\) gives the required counterexample. It satisfies the eventual envelope because its spectrum is finite. This completes Theorem~\ref{thm}.

\section*{Scope, further extensions, and assurance}
The octave envelope is bounded and may have arbitrary gaps or abrupt changes. The converse concerns the whole class. The construction does not require an arithmetic realization of the spectrum. The detection proof uses the time-domain remainder. Removing that hypothesis, or treating unrestricted unbounded envelopes, lies outside the stated scope.

\paragraph{Research standard, status and verification.}
Theorem~1 retains candidate status under the author's published research and verification protocol, the AI Assisted Mathematical Research Public Release Standard (AIM-R v2.6, editorial edition 2 \cite{aimr}). All proved results in this paper are formalized and verified in Lean. This covers Theorem~1 and Lemmas~1 and~2. The two sparse examples illustrate the classification and have no separate Lean declarations. Codex rebuilt the Lean~4.19.0 project from empty project output using pinned dependency binaries. The kernel accepted the complete formal statements. The transitive axiom audit found only propositional extensionality, classical choice and quotient soundness. The edition-specific statement map records the AI comparisons of the formal and printed statements. The verification report describes the scope of the written-proof reviews. The exposition follows \cite{read}.

Robert Barritz directed the research and is responsible for corrections. Codex assisted with the arguments and manuscript, GPT formalized the results and reviewed the written proof in a separate session. Claude contributed to the original investigation and conducted adversarial AI reviews of an early draft and this publication cycle. No qualified human mathematical examination is documented. The companion \texttt{octave-envelope-v1-support.zip} contains the editable sources, predecessor papers and the Verification and Reproducibility Report at \texttt{verification/report.pdf}. For comments and corrections, use \url{https://tally.so/r/XxVr7O} and identify the version and statement or page.

\enlargethispage{2\baselineskip}

\end{document}